\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor,etoolbox,needspace}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Sharp inverse projection estimates for linear images of bodies of revolution},
pdfauthor={Ziming Wang},
pdfsubject={Hausdorff stability from brightness data for independent axes}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\sph}{\mathbb S^d}
\newcommand{\dist}{d_{\mathrm H}}
\newcommand{\td}{\widetilde D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cR}{\mathcal R}
\newcommand{\cB}{\mathcal B}
\newcommand{\avg}[1]{\langle #1\rangle}
\allowdisplaybreaks[1]
\title{\bfseries Sharp inverse projection estimates\\for linear images of bodies of revolution}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.15em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
We determine the sharp Hausdorff modulus for recovering an origin-symmetric convex body
in $\R^n$, $n\ge3$, from its hyperplane projection volumes when the body is a linear
image of a body of revolution. The two bodies may have different axes and different
linear maps. Between fixed concentric balls, an $L^p$ error at most $s$ gives a worst
possible error of order $s^{\min\{1/(n-1),\,1/(1+(n-1)/p)\}}$ for $1\le p\le\infty$,
with the additional factor $(\log(1/s))^{3/4}$ exactly at $n=3$, $p=2$.
On this class the optimal exponent in both distances of Bourgain and Lindenstrauss
\cite[Theorem~4]{BL} is $1/(n-1)$.
\end{abstract}

\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\linespread{0.89}\footnotesize\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
For a convex body $K$ in $\R^n$, $n=d+1\ge3$, its brightness in a direction $u\in\sph$
is the $d$-dimensional volume of its orthogonal projection onto $u^\perp$. Write
$$
 h_K(v)=\max_{x\in K}x\cdot v,\quad b_K(u)=|K\mid u^\perp|=h_{\Pi K}(u),
$$
where $\Pi K$ denotes the projection body. We extend $b_K$ by positive homogeneity
of degree one. When $K$ is symmetric about the origin, its brightness determines $K$
by Cauchy's projection formula, injectivity of the cosine transform on even measures
and Minkowski's uniqueness theorem \cite{Kid,Sch}. How well does this determination
withstand errors concentrated in a small set of directions?

Throughout the paper the bodies are compact, convex, symmetric about the origin and
have nonempty interior. For two such bodies Bourgain and Lindenstrauss
\cite[Theorem~4, (1.22) and (1.23)]{BL} studied the distances
$$
 D(K,L)=\|\log h_K-\log h_L\|_\infty,\quad
 \td(K,L)=\inf_{T\in GL_n(\R)}D(TK,L).
$$
The inequality $D(K,L)\le t$ means $e^{-t}L\subset K\subset e^t L$.
The second distance identifies linearly equivalent bodies.
For the inverse map $\Pi K\mapsto K$ they obtained every positive exponent less
than $2/[n(n+4)]$, locally for $D$ and globally for $\td$, and suggested that
the optimal exponent should have order $1/n$.

For bodies between fixed inner and outer balls, Kiderlen \cite{Kid} bounded the
Hausdorff distance by any positive power below $2/[n(n+1)]$ of the $L^2$ brightness
error. In \cite[Theorems~1.1 and~1.2]{Wang} the author obtained the exponent
$2(n-2)/((n-1)(3n-5))$ for the same data, giving order $1/n$ for both logarithmic
distances. A symmetric truncation of a cube excludes exponents above $1/(n-1)$
\cite[Section~3]{Sheet}, \cite[Section~5.2]{Wang}. The same problem sheet
records the matching estimate for nested bodies. A change of axis alone
can produce pairs for which neither body contains the other.
The unpublished revision
\cite[Theorem~1.1]{Inv} gives $1/n$ for the two distances. These bounds leave
a gap in each fixed dimension. We shall use none of these inverse estimates.

We consider bodies obtained by applying a linear map to a body of revolution.
For a smooth body of revolution of positive curvature, the slope of a meridian
determines the surface integral in Cauchy's formula. Mielke-Sulz \cite[pp.~12--13]{MS} uses this parametrization
to study the volume of the projection body. Here we keep the dependence on the
projection direction. After an Abel inversion the data control a primitive of the
$d$th power of the horizontal contact radius. The support function involves the
first power of this radius. Recovering it is least stable when that radius is small.
A second difficulty arises near the axis, where the set of measured directions
has small area. Each of these effects determines the modulus for a range of $p$.

\subsection{Main results}
Let $\cR$ consist of all invertible linear images of origin-symmetric
convex bodies of revolution in $\R^n$. By revolution we mean invariance
under rotations fixing some line pointwise. The axes and linear maps
for different bodies are independent. Write $B^n$ for the Euclidean
unit ball and, for $0<r<R$, set
$$
 \cK(r,R)=\{K\in\cR:rB^n\subset K\subset RB^n\}.
$$
For $1\le p\le\infty$ use surface measure on $\sph$ and write
$$
 \eta_p(K,L)=\|b_K-b_L\|_p,\quad
 \dist(K,L)=\|h_K-h_L\|_\infty,\quad
 \gamma_p=\min\{1/d,1/(1+d/p)\}.
$$
We take $1/\infty=0$.

\begin{theorem}\label{th:mod}
Let $0<r<R$ and $1\le p\le\infty$. For all sufficiently small $s>0$,
\begin{equation}\label{eq:mod}
 \sup_{\substack{K,L\in\cK(r,R)\\\eta_p(K,L)\le s}}\dist(K,L)
 \sim
 \begin{cases}
 s^{1/2}(\log(1/s))^{3/4},&d=p=2,\\
 s^{\gamma_p},&\text{otherwise}.
 \end{cases}
\end{equation}
The comparison constants and the threshold for $s$ depend only on $n,p,r,R$.
The lower bounds hold for bodies of revolution with a common axis.
\end{theorem}

Thus for $n\ge4$ the power $1/(n-1)$ holds already at the data
exponent $p=(n-1)/(n-2)$. For $n=3$ it holds for every $p>2$
and fails at $p=2$.

\begin{theorem}\label{th:log}
For all $K,L\in\cR$ we have
\begin{align*}
 D(K,L)&\lesssim_n D(\Pi K,\Pi L)^{1/d}
                             &&\text{if }D(\Pi K,\Pi L)\le 1,\\
 \td(K,L)&\lesssim_n\td(\Pi K,\Pi L)^{1/d}.
\end{align*}
Neither exponent can be increased.
\end{theorem}
We make no deduction about the optimal fixed-dimensional exponent
for arbitrary convex bodies from the upper estimates on $\cR$.

\subsection{Organization}
Section~\ref{sec:profiles} gives the two profiles and the one-sided inverse kernel.
We first treat a common axis in Section~\ref{sec:coax}. At $d=p=2$ the interaction
of the kernels at different scales determines the power of the logarithm.
Section~\ref{sec:axes} controls a change of axis by comparing one of the bodies
with a ball. In Section~\ref{sec:linear} a normalization depending only on the
brightness reduces linear images to bodies of revolution. Section~\ref{sec:examples}
gives three families attaining the lower bounds.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item We write $A\lesssim B$ if $A\le CB$, where $C$ depends only on $d,p,r,R$
and fixed auxiliary cutoffs. We write $A\sim B$ for the two opposite inequalities.
The subscript $n$ indicates dependence on dimension alone.
\item For quantities attached to two bodies, $\Delta$ denotes the value for the
first minus the value for the second. Write $\avg t=\sqrt{1+t^2}$.
\item We denote the conjugate exponent of $p$ by $p'$ and set
\begin{equation}\label{eq:letters}
 \lambda=1/p,\quad \alpha=(d-1)/2,\quad
 \beta=\alpha+\lambda,\quad q=1/(1+\beta),\quad \zeta=1/(1+d\lambda).
\end{equation}
\end{itemize}
We shall use the comparison
\begin{equation}\label{eq:q}
 q\ge\gamma_p=\min\{1/d,\zeta\}.
\end{equation}
Indeed, $\beta\le d-1$ for $p\ge2$, whereas $\beta\le d\lambda$ for $p\le2$.

\section{Profiles and Abel inversion}\label{sec:profiles}
\subsection{Contact radii}
We first take $rB^n\subset K\subset RB^n$ with axis of revolution $\R e_n$.
By central symmetry it has the form
$$
 K=\{(y,z)\in\R^d\times\R: |y|\le A_K,\ |z|\le Z_K(|y|)\}
$$
for a nonnegative continuous concave nonincreasing function $Z_K$.
Write $A=A_K$ and $P_K(x)=-Z_K'(x)$, defined almost everywhere
on $(0,A)$. The latter is nonnegative, nondecreasing and integrable.
For $t\ge0$ define
\begin{align}
 H_K(t)&=h_K(t e_1,1)=Z_K(A)+\int_0^A\max(t,P_K(x))\,dx ,
                                                   \label{eq:H}\\
 F_K(t)&=A^{d-1}Z_K(A)+\int_0^A x^{d-1}\max(t,P_K(x))\,dx .
                                                   \label{eq:F}
\end{align}
In fact, $tx+Z_K(x)=Z_K(A)+\int_0^x t\,dy+\int_x^A P_K(y)\,dy$.
Monotonicity of $P_K$ shows that the largest maximizing radius is
$a_K(t)=|\{x\in(0,A):P_K(x)\le t\}|$. This proves \eqref{eq:H}.
The right difference quotients of the maximum in both integrals are bounded
by one and tend to the indicator of that set. We use right derivatives and obtain
\begin{equation}\label{eq:radius}
 H_K'(t)=a_K(t),\quad F_K'(t)=a_K(t)^d/d,\quad
 \int_0^\infty (A-a_K(t))\,dt=\int_0^\infty t\,da_K(t)\le R .
\end{equation}
The last two integrals equal $\int_0^A P_K=Z_K(0)-Z_K(A)$
by the distribution of the slopes. In particular
$0\le A-a_K(t)\le R/t$ for $t>0$.

Let $X$ be the absolute value of the first coordinate of a uniform
point on $\mathbb S^{d-1}$, of density $c_d(1-x^2)^{\alpha-1}$
on $(0,1)$. Define
\begin{equation}\label{eq:abel}
       \cB_K(t)=|\mathbb S^{d-1}|^{-1} b_K(e_1,t)
                 =\mathbb E\, X F_K(t/X).
\end{equation}
We use Cauchy's formula $b_K(v)=\tfrac12\int_{\partial K}|v\cdot\nu|\,d\mathcal H^d$
for outer unit normal $\nu$ \cite{Kid,Sch}. The two graphs account for the
part of the boundary with $|y|<A$.
Their vector area elements at $y=x\omega$ are
$(P_K(x)\omega,\pm1)x^{d-1}\,dx\,d\omega$. The average of the two
absolute scalar products with $(e_1,t)$ gives
$\max(t,P_K(x)|\omega_1|)$ before the radial weight. The vertical
side, with area element $A^{d-1}\,dz\,d\omega$, contributes $A^{d-1} Z_K(A)\mathbb E X$ after normalization.
These formulas hold also at the level of the nonsmooth examples
below, since the graphs are locally Lipschitz on the interior,
the slopes are integrable and the rims of the side have zero surface area.

The surface element at $(\omega,t)/\avg t$ is
$\avg t^{-d-1}\,dt\,d\omega$. Thus for two bodies about the same axis
\begin{align}
 \dist(K,L)&=\sup_{t\ge0}|\Delta H(t)|/\avg t ,\label{eq:distance}\\
 \eta:=\eta_p(K,L)&\sim
 \left\|\frac{\Delta\cB(t)}{\avg t}\right\|_
 {L^p((0,\infty),\avg t^{-d-1}\,dt)} .                   \label{eq:data}
\end{align}
In \eqref{eq:distance} the pole is $t=0$, while in \eqref{eq:data}
it is $t=\infty$. Brightness at the pole is the volume of the
$d$-ball of radius $A_K$. The brightness functions are uniformly
Lipschitz since the projection bodies have uniformly bounded
circumradius. If the brightness error at the pole is $E>0$, it is at least
$E/2$ on a cap of radius $cE$. Thus $\eta\gtrsim E^{1+d/p}$, also for
$p=\infty$. Since $A_K,A_L\ge r$, this gives
\begin{equation}\label{eq:pole}
                      |A_K-A_L|\lesssim \eta^\zeta .
\end{equation}

\subsection{One-sided inversion}
Choose $\varphi\in C_c^\infty((-1,0))$ nonnegative of integral one.
For $0<h\le 1/4$ write $\varphi_h(z)=h^{-1}\varphi(z/h)$ and
$$
               \cM_h F(t)=\int\varphi_h(z)F(te^z)\,dz .
$$
\begin{lemma}\label{lem:inversion}
There is a smooth kernel $k_h$ supported on $[-h,\infty)$ such that
\begin{equation}\label{eq:invert}
        \cM_h F_K(t)=\int k_h(z)\cB_K(te^z)\,dz,\quad t>0 .
\end{equation}
The integrals $\int k_h(z)\,dz$ are uniformly bounded and for $j=0,1$,
\begin{equation}\label{eq:kernel}
 |k_h^{(j)}(z)|\lesssim
 \begin{cases}
      (h+|z|)^{-1-\alpha-j},&-h\le z\le1,\\
      e^{-(d+1)z},&z>1.
 \end{cases}
\end{equation}
In particular
\begin{equation}\label{eq:weak}
 |\cM_h\Delta F(t)|\lesssim \eta h^{-\beta} W(t),\quad
             W(t)=t^{-\lambda}\avg t^{1+(d+1)\lambda}.
\end{equation}
\end{lemma}

\begin{proof}
For a measure $\mu$ write $O_\mu g(x)=\int g(x+u)\,d\mu(u)$, using
a density as the subscript when it exists. By \eqref{eq:abel},
in the variable $x=\log t$ the map from $F_K(e^x)$ to
$\cB_K(e^x)$ is $O_{K_\alpha}$, where
$$
 K_b(u)=c_de^{-2u}(1-e^{-2u})^{b-1}1_{\{u>0\}} .
$$
Its Laplace transform at $s\ge0$ is
$$
            \frac{c_d}2\frac{\Gamma(1+s/2)\Gamma(b)}
                              {\Gamma(1+s/2+b)} .
$$
When $\alpha$ is an integer take $l=\alpha$ and $\nu_\alpha=\delta_0$.
Otherwise take $l=\alpha+1/2$ and $d\nu_\alpha(u)=e^{-2\alpha u}K_{1/2}(u)\,du$.
Multiplication of the transforms shows that $\nu_\alpha*K_\alpha$ is a
dimensional constant times the convolution of
$e^{-2ju}1_{\{u>0\}}$ for $1\le j\le l$.
Indeed the gamma quotient in the product reduces, up to a constant, to
$\Gamma(1+s/2)/\Gamma(1+s/2+l)$. The kernels have a finite exponential
moment of order one. This justifies composing the integrations by Fubini
since $F_K(e^x)$ and $\cB_K(e^x)$ are $O(1+e^x)$. For each factor
$$
 (2j-\partial_x)\int_0^\infty g(x+u)e^{-2ju}\,du=g(x)
$$
in distributions. Testing the resulting identity against a translate of
$\varphi_h$ transfers the derivatives to that function and yields
\begin{equation}\label{eq:testkernel}
 k_h=\mathcal I[\varphi_h],\quad
 \mathcal I[\chi]=C_d \nu_\alpha*\left[\prod_{j=1}^l(2j+\partial_z)\chi\right].
\end{equation}
More generally, \eqref{eq:invert} holds with $\varphi_h$ replaced by any
$\chi\in C_c^\infty((-h,0))$ and $k_h$ by $\mathcal I[\chi]$.

Only the constant term of the differential operator contributes to
$\int k_h$. The bounds \eqref{eq:kernel} follow immediately in the integer case.
In the other case the density of $\nu_\alpha$ is $O(u^{-1/2})$ near zero.
For $|z|\le h$ use this estimate directly, giving the bound
$C h^{1/2-l-j-1}$. For $z>h$ move all derivatives to this density.
Its derivative of order $a$ is $O_a(u^{-1/2-a})$ for $0<u\le2$
and $O_a(e^{-(d+1)u})$ for $u\ge1$. These bounds for $\mathcal I[\chi]$
need only $\|\chi^{(a)}\|_\infty\lesssim_a h^{-1-a}$ for $0\le a\le l+1$
and the stated support.

In logarithmic coordinates \eqref{eq:data} becomes
$\|\Delta\cB(e^x)/W(e^x)\|_{L^p(dx)}\sim\eta$.
For $z\ge-h$ we have
$W(te^z)\lesssim W(t)e^{(1+d\lambda)z}$.
The norm in $L^{p'}(dz)$ of $k_h(z)e^{(1+d\lambda)z}$ is
$O(h^{-\beta})$ by \eqref{eq:kernel}. For $p=1$ the tail is
only bounded, which suffices. H\"older's inequality gives
\eqref{eq:weak}.
\end{proof}

\section{Upper bounds for a common axis}\label{sec:coax}
In the upper estimates for bodies of revolution we may first work with smooth
bodies of positive curvature. Convolve the support function on $SO(n)$ with
a smooth conjugation-invariant approximate identity and add a positive constant
tending to zero. An average of support functions is a support function, and
the constant makes the spherical Hessian plus the support function times the
metric positive definite. Conjugation invariance preserves the rotations about
the axis, and the functions remain even. The new bodies lie between $rB^n$ and
$2RB^n$ for sufficiently small smoothing scales. Uniform convergence of their
support functions gives inclusions between $(1\pm o(1))$ dilates of the
original body since $h_K\ge r$. Monotonicity and degree $d$ under dilations
give uniform convergence of the brightness functions as well. We use $\eta$
for a sufficiently small positive upper bound on the data error, so the case
of identical data follows by letting $\eta$ decrease to zero.

\subsection{A Stieltjes identity}
For $t>0$ define
$$
 u(t)=\max(a_K(t),a_L(t)),\quad
 J(t)=\frac d{\sum_{i=0}^{d-1}a_K(t)^i a_L(t)^{d-1-i}}
                 \sim u(t)^{1-d}.
$$
Then $J$ is nonincreasing and $\Delta H'=J\Delta F'$ by
\eqref{eq:radius}. The contact radii here are continuous and
strictly increasing. Fix $T\ge4$ sufficiently large that
$a_K(t),a_L(t)\ge r/2$ for $t\ge T/2$.
We have
\begin{equation}\label{eq:parts}
 \Delta H(t)=J(t)\Delta F(t)+\int_t^\infty\Delta F(v)\,dJ(v),
 \quad \int_T^\infty v\,|dJ(v)|\lesssim1 .
\end{equation}
Indeed the two-variable function defining $J$ has bounded derivatives
when both radii exceed $r/2$, so the integral bound follows from
\eqref{eq:radius}. Since $Z_K(A_K)=0$, dominated convergence gives
$H_K(t)-A_K t\to0$ and $F_K(t)-A_K^d t/d\to0$, and likewise for $L$.
The errors in these two limits are integrals of $(P_K-t)_+$, dominated
by $P_K$ times a bounded weight. Furthermore
$t|J(t)-J(\infty)|\le\int_t^\infty v\,|dJ(v)|\to0$.
Since $J(\infty)(A_K^d-A_L^d)/d=A_K-A_L$, this proves
$\Delta H(t)-J(t)\Delta F(t)\to0$. Integrating
$d(\Delta H-J\Delta F)=-\Delta F\,dJ$ proves the identity.

For $t\le T$ the tail $v\ge T$ contributes at most a constant
times $\sup_{v\ge T}|\Delta F(v)|/v$.
For $t\ge T$ this quantity also controls $|\Delta H(t)|/\avg t$.
On $0<t_0\le t\le T$ we can bound the other contributions to
\eqref{eq:parts} by
\begin{equation}\label{eq:shell}
 C\sum_I\sup_{v\in I} u(v)^{1-d}|\Delta F(v)|,
\end{equation}
where $I$ ranges over the nonempty subintervals obtained by splitting
$[t_0,T]$ according to dyadic values of $u$. Indeed the variation
of $J$ on each such interval is bounded by a constant times its
infimum there. We may instead split in $t$ if $u(t)\sim t$.

\subsection{The large parameter range}
For $T\le t\le\eta^{-\zeta}$ and $e^{-1/4}t\le v\le t$,
\eqref{eq:radius} and \eqref{eq:pole} give
$|\Delta F'(v)|\lesssim t^{-1}+\eta^\zeta\lesssim t^{-1}$.
Thus \eqref{eq:weak} gives
$$
       |\Delta F(t)|\lesssim h+\eta h^{-\beta}t^{1+d\lambda}.
$$
Take $h=(\eta t^{1+d\lambda})^q/4$.
For $t>\eta^{-\zeta}$ use $F_K(t)=A_K^d t/d+O(1)$
and \eqref{eq:pole}. In the intermediate range the bound after division
by $t$ is $C\eta^q t^{(1+d\lambda)q-1}$. Its maximum occurs at one of
the two endpoints. We obtain
\begin{equation}\label{eq:far}
                 \sup_{t\ge T}|\Delta F(t)|/t\lesssim
                              \eta^q+\eta^\zeta .
\end{equation}

\subsection{The bounded parameter range}
For $0<t\le T$, the contact radii give $|\Delta F'(v)|\lesssim u(t)^d$
on $0<v\le t$. Thus \eqref{eq:weak} gives
\begin{equation}\label{eq:balance}
       |\Delta F(t)|\lesssim h t u(t)^d+
                           \eta h^{-\beta}t^{-\lambda}.
\end{equation}
Choose $t_0$ with $t_0^{1+\lambda}u(t_0)^d=\eta$. The left side is continuous,
increases from zero and is bounded below at $T$ independently of the bodies.
For $t\ge t_0$ in this range take
$h=(\eta/(t^{1+\lambda}u(t)^d))^q/4$. Then
$$
 u(t)^{1-d}|\Delta F(t)|\lesssim
                \eta^q t^{\alpha q}u(t)^{1-dq}.
$$
Here $1-(1+\lambda)q=\alpha q$. Since $t\le T$ and
$u(t_0)\gtrsim\eta^{1/d}$, the sum in \eqref{eq:shell} is at most
$$
 C\eta^q\sum_{u(t_0)/2\le 2^k\le R}2^{k(1-dq)}.
$$
When $q>1/d$ the first scale gives $O(\eta^q\eta^{(1-dq)/d})=O(\eta^{1/d})$.
When $q<1/d$ the last scale gives $O(\eta^q)$. Equality $q=1/d$ is possible only for
$(d,p)=(3,1)$ or $(2,2)$. In the first case the bound
$C\eta^{1/3}\log(1/\eta)$ suffices since $\zeta=1/4$.
Below $t_0$ use
$$
 |\Delta H(t)-\Delta H(t_0)|\le t_0u(t_0)
    =\eta^{1/d} t_0^{1-(1+\lambda)/d}\lesssim \eta^{1/d}.
$$
Together with \eqref{eq:q} and \eqref{eq:far}, this proves the
upper bound in \eqref{eq:mod} for a common axis except when $d=p=2$.

\subsection{The critical logarithm}
Let $d=p=2$, so $\alpha=1/2$ and $\beta=1$.
Set $N=1+|\log\eta|$, $\tau=\eta^{1/2}N^{-1/4}$ and now choose
$t_0$ by $t_0^{3/4}u(t_0)=\tau$.
The variation below $t_0$ is at most $t_0u(t_0)\lesssim\tau$.
For $t_0\le t\le T$ take $h(t)=\tau/(4t^{3/4}u(t))$.
With $y=\log t$, define functions on the real line by
$$
 b(x)=\Delta\cB(e^x)/W(e^x),\quad
 L_t(x)=u(t)^{-1} k_{h(t)}(x-y)W(e^x).
$$
Then $\|b\|_2\lesssim\eta$ and by \eqref{eq:invert},
$$
    u(t)^{-1}|\Delta F(t)|\lesssim
         \tau+\left|\int b(x)L_t(x)\,dx\right|.
$$
By \eqref{eq:kernel} the $L^1$ and $L^\infty$ norms of
$k_h(z)e^{2z}$ are $O(h^{-1/2})$ and $O(h^{-3/2})$.
As $W(te^z)\lesssim t^{-1/2}e^{2z}$ for $t\le T$, $z\ge-h$,
and $u(t)^{-1}t^{-1/2}h(t)^{-1}=4\tau^{-1}t^{1/4}$,
we obtain
$$
 \|L_t\|_1\lesssim\tau^{-1}h(t)^{1/2},\quad
 \|L_t\|_\infty\lesssim\tau^{-1}h(t)^{-1/2}.
$$
Since $u(t_0)=\tau t_0^{-3/4}\gtrsim\tau$, there are $O(N)$ intervals
in \eqref{eq:shell}. Choose one point
$t_i$ in each, in increasing order. Then for $j\ge i$,
$h(t_j)/h(t_i)\lesssim 2^{i-j}$ by monotonicity in $t$ and
the dyadic separation of the radii. Consequently
$$
       |\langle L_{t_i},L_{t_j}\rangle|
                   \lesssim\tau^{-2}2^{-|i-j|/2}.
$$
Taking $\epsilon_i$ to be the sign of $\langle b,L_{t_i}\rangle$ gives
$$
 \left\|\sum_i\epsilon_i L_{t_i}\right\|_2^2
 \lesssim\tau^{-2}\sum_{i,j}2^{-|i-j|/2}\lesssim N\tau^{-2}.
$$
Cauchy--Schwarz then yields
$$
 \sum_i u(t_i)^{-1}|\Delta F(t_i)|
 \lesssim N\tau+\eta\sqrt N/\tau\lesssim\eta^{1/2}N^{3/4}.
$$
Taking the supremum separately in each interval proves the
required estimate by \eqref{eq:parts}--\eqref{eq:shell}
and \eqref{eq:far}.

\section{Changing the axis}\label{sec:axes}
\subsection{Rotations and the oscillation of brightness}
Let $K,L$ have axes $e,e'$ and brightness functions
$g_e(u)=g(u\cdot e)$ and $f_{e'}(u)=f(u\cdot e')$.
We may change the signs of the axes so their angle $\theta$
is at most $\pi/2$. Rotational invariance gives
$\|g_v-f_w\|_p=\eta$ for every pair $v,w$ of angle $\theta$.
There exist $v,w$ such that $e,v,w$ have all pairwise angles
equal to $\theta$, since the corresponding Gram matrix has eigenvalues $1+2\cos\theta$
and $1-\cos\theta$ (twice) and $n\ge3$.
Comparing $g_e,f_v,g_w,f_e$ in order gives
\begin{equation}\label{eq:three}
                  \|g_e-f_e\|_p\le3\eta.
\end{equation}
By the common-axis bound we may therefore replace $L$ by a rotation
of $L$ through angle $\theta$, provided we can control the error
in its support function.

Two directions at angle at most $2\theta$ admit a third direction
at angle $\theta$ from each. For angle $\omega<\pi$ use the unit
bisector times $\cos\theta/\cos(\omega/2)$ and complete it to unit
length perpendicularly to both directions. For $\omega=\pi$ take a perpendicular direction. For axes $v,w$
at angle $\theta$, \eqref{eq:three} gives
$\|f_v-f_w\|_p\le\|f_v-g_v\|_p+\|g_v-f_w\|_p\le4\eta$.
Using the third direction, the brightness $b=b_L$ therefore satisfies
\begin{equation}\label{eq:rotate}
 \|b-b\circ U\|_p\le8\eta
\end{equation}
whenever $U$ moves the axis through at most $2\theta$.
We prove the required bound for the rotation in the plane of the
two axes, taking $\theta>0$.

We will use a comparison with a ball of radius between $r$ and $R$.
If a body has support within $C\sigma^2$ of this ball's support,
each contact point has normal component at least the ball radius
minus $C\sigma^2$, and norm at most that radius plus $C\sigma^2$.
By Pythagoras the tangential component is $O(\sigma)$. This component
is the spherical gradient of the support function in the smooth case.
Integrating along great circles and passing to the limit gives a Lipschitz
constant $O(\sigma)$ also for nonsmooth bodies.
Thus the change of support under the indicated rotation is
\begin{equation}\label{eq:min}
                 O(\min(\sigma^2,\theta\sigma)).
\end{equation}

\subsection{Uniform data}
We first establish the estimate
\begin{equation}\label{eq:near}
    \dist(K,L)\lesssim \eta_\infty(K,L)^{2/(d+1)}
\end{equation}
for a body of revolution $K$ and a ball $L$ in the radius class.
Use the axis of $K$ and write $\eta=\eta_\infty(K,L)$ for this proof.
For $0<t\le T$ set $w=|a_K(t)-a_L(t)|$. The ball has
$a_L(t)=A_L t/\avg t$. If $w>0$, on a one-sided interval of
length $cw$ next to $t$ the difference has constant sign and
absolute value at least $w/2$. Indeed, take the interval to the
right if the difference is positive, and to the left otherwise,
using monotonicity of $a_K$ and the Lipschitz bound for $a_L$.
In the negative case $w\le A_L t$, so $c$ can be chosen sufficiently
small to stay above $t/2$. On a subinterval of comparable length
at parameters comparable to $t+w$ we then have
$$
                |\Delta F'|\gtrsim w(t+w)^{d-1}.
$$
Choose two averages as in \eqref{eq:invert} there, both with
$h=c' w/(t+w)$, with supports separated by at least $c'' w$.
For instance place the endpoints at a quarter and three quarters
of the subinterval, taking $c'$ sufficiently small.
Their difference has absolute value at least $c_1 w^2(t+w)^{d-1}$.
By \eqref{eq:weak} it is at most $C\eta((t+w)/w)^\alpha$.
Hence
\begin{equation}\label{eq:w}
 w^{2+\alpha}(t+w)^\alpha\lesssim\eta,\quad
 w\lesssim \min(\sigma,V(t)),\quad
 \sigma=\eta^{1/(d+1)},\quad V(t)=(\eta t^{-\alpha})^{1/(2+\alpha)} .
\end{equation}
For $\sigma\le t\le T$, $u(t)\sim t$ and $V(t)\le t$.
On $t/2\le v\le t$ we have $|\Delta F'(v)|\lesssim t^{d-1}V(t)$.
In \eqref{eq:weak} use $h=V(t)/(4t)$. Restoring the point value gives
$$
         |\Delta F(t)|\lesssim t^{d-1} V(t)^2+
               \eta(t/V(t))^\alpha\lesssim t^{d-1} V(t)^2 .
$$
Sum \eqref{eq:shell} in dyadic intervals of $t$.
The sum of the squared $V$ values is $O(V(\sigma)^2)=O(\sigma^2)$.
For $p=\infty$ we have $q=2/(d+1)$ and $\zeta=1$.
Thus \eqref{eq:far} gives the same bound, and the
variation of $\Delta H$ below $\sigma$ is $O(\sigma^2)$ by \eqref{eq:w}.
This proves \eqref{eq:near}.

Return to \eqref{eq:rotate} with $p=\infty$.
By subdividing great circle arcs into steps of size at most
$2\theta$, the oscillation of $b$ is $O(\eta/\theta)$.
Compare $L$ with a ball whose brightness is $\min b$.
By \eqref{eq:near}, \eqref{eq:min} applies with
$\sigma=(\eta/\theta)^{1/(d+1)}$, also when the ratio is bounded
below by a constant, using the radius bounds. Splitting at
$\theta=\eta^{1/(d+2)}$ we obtain the error $O(\eta^{2/(d+2)})$.
Since $2/(d+2)\ge1/d$, this proves the result for uniform data.

\subsection{Smoothing the brightness for finite data exponents}
Assume $1\le p<\infty$. Write $m=d-1+\lambda=2\alpha+\lambda$,
so $m>1$, $m>\beta$ and $m\ge d\lambda$. Take
\begin{equation}\label{eq:sigma}
 \sigma=\max\{\eta^{1/(m+2)},(\eta/\theta)^{1/(m+1)}\},\quad
 D_0=\sigma^{m+2},\quad D_1=\sigma^{m+1}.
\end{equation}
We may suppose $\sigma$ is small. Otherwise either $\eta$ is bounded
below or $\theta\lesssim\eta$, and the radius bounds suffice.

Average $b$ on $SO(n)$ with a smooth central probability density
at scale $c\theta$, obtaining $b_0$ with the same axis. In exponential
coordinates take a smooth radial bump of this scale and normalize its
mass. For $c$ small, its support moves every direction by at most
$\theta$, and first invariant derivatives of the kernel have
$L^1$ norm $O(\theta^{-1})$. In detail, if $\xi$ is this density and
$b_0(u)=\int b(Uu)\xi(U)\,dU$ with Haar probability measure $dU$,
differentiating $b_0(\exp(tX)u)$ at zero differentiates
$\xi(U\exp(-tX))$ after a change of variables. This derivative has
mean zero, so we can subtract $b(u)$ from $b(Uu)$. Applying Minkowski's
inequality and \eqref{eq:rotate} to each coordinate rotation gives
\begin{equation}\label{eq:smooth}
 \|b-b_0\|_p\lesssim\eta\le D_0,\quad
 \|\nabla_{\sph} b_0\|_p\lesssim\eta/\theta\le D_1 .
\end{equation}
We compare this body to the ball whose constant brightness is the
equatorial value of $b_0$. The next lemma is stated with the body
denoted by $K$ and the comparison ball by $L$.

\begin{lemma}\label{lem:near}
Let $1\le p<\infty$ and $0<\sigma<1$. Let $K$ be a body of revolution
between $rB^n$ and $RB^n$. Suppose $b_0$ is smooth, even and invariant
under rotations about the same axis, with $|B^d|r^d\le b_0\le |B^d|R^d$ and
$$
 \|b_K-b_0\|_p\lesssim D_0=\sigma^{m+2},\quad
 \|\nabla_{\sph} b_0\|_p\lesssim D_1=\sigma^{m+1}.
$$
If $L$ is the ball centered at the origin with brightness equal to the
equatorial value of $b_0$, then $\dist(K,L)\lesssim\sigma^2$.
The constant also depends on the constants in the two bounds above.
\end{lemma}

The average $b_0$ in \eqref{eq:smooth} has the required range by positivity
of the averaging kernel. Applying the lemma to the body of brightness $b$
and using \eqref{eq:min} and \eqref{eq:sigma} gives a
rotation error $O(\eta^{2/(m+2)})$. For $\theta\ge\eta^{1/(m+2)}$ use
$\sigma^2=\eta^{2/(m+2)}$. Otherwise
$\theta\sigma=\eta^{1/(m+1)}\theta^{m/(m+1)}\le\eta^{2/(m+2)}$.
Since $m+2=d+1+\lambda\le2d$, this error is admissible for every $p$.

\subsection{Two estimates for local averages}
For the proof of Lemma~\ref{lem:near}, write
$$
       \Delta\cB(t)=\avg t\,(g(t)+v(t)),\quad g(0)=0 ,
$$
where, writing $u_t=(e_1,t)/\avg t$ and $\omega_{d-1}=|\mathbb S^{d-1}|$,
$$
 g(t)=\frac{b_0(u_t)-b_0(u_0)}{\omega_{d-1}},\quad
 v(t)=\frac{b_K(u_t)-b_0(u_t)}{\omega_{d-1}}.
$$
The equatorial normalization will give a power of $t$ in the first estimate below.
By the change of variables in \eqref{eq:data}, the $L^p$ norms
of $g'$ on $(0,2eT)$ with measure $dt$ and of
$\partial_s g(1/s)$ on $(0,1)$ with measure $s^{d-1}\,ds$ are
$O(D_1)$. The norms of $v(t),v(1/s)$ in the corresponding spaces
are $O(D_0)$. Integration and H\"older give
\begin{align}
 |g(t)|&\lesssim D_1 t^{1-\lambda}\quad(0<t\le 2eT), \label{eq:equator}\\
 |g(1/s)|&\lesssim D_1 A(s)\quad(0<s\le 1),\quad
 A(s)=\begin{cases}
      1& d\lambda<1,\\
      1+\log(1/s)&d\lambda=1,\\
      s^{1-d\lambda}&d\lambda>1 .
 \end{cases}\label{eq:g}
\end{align}
Indeed, for $p>1$ integration from $s$ to $1$ costs
$(\int_s^1 u^{-(d-1)/(p-1)}\,du)^{1/p'}\lesssim A(s)$, and the value at $1$
is controlled by \eqref{eq:equator}. For $p=1$ use the maximum reciprocal
weight $s^{1-d}$ on $[s,1]$.

Define
$$
 L(h)=\begin{cases}
     1&\beta<1,\\
     1+|\log h|&\beta=1,\\
     h^{1-\beta}&\beta>1,
 \end{cases}
 \quad\overline F(s)=sF(1/s),\quad
 \overline{\cM}_h f(s)=\int\varphi_h(z)f(se^{-z})\,dz .
$$
Write $\partial_{\log t}=t\partial_t$ and likewise for $s$.
Both averages commute with the corresponding logarithmic derivatives.
For $0<t\le2T$ we have
\begin{align}
 |\cM_h\Delta F(t)|
 &\lesssim D_0 t^{-\lambda} h^{-\beta}
              +D_1 t^{1-\lambda} L(h),\label{eq:low0}\\
 |\cM_h\partial_{\log t}\Delta F(t)|
 &\lesssim D_0 t^{-\lambda}h^{-1-\beta}
              +D_1 t^{1-\lambda} h^{-\beta}.\label{eq:low1}
\end{align}
For $0<s\le 2/T$,
\begin{align}
 |\overline{\cM}_h\Delta\overline F(s)|
 &\lesssim D_0 s^{-d\lambda} h^{-\beta}
       +D_1\left(A(s)+s^{1-d\lambda}L(h)\right),\label{eq:high0}\\
 |\overline{\cM}_h\partial_{\log s}\Delta\overline F(s)|
 &\lesssim D_0 s^{-d\lambda}h^{-1-\beta}
              +D_1 s^{1-d\lambda} h^{-\beta}.\label{eq:high1}
\end{align}

For the reciprocal variable it is essential to change the test function in
\eqref{eq:testkernel}. Set $\chi_h(z)=e^{-z}\varphi_h(z)$ and
$\widehat k_h(z)=e^z\mathcal I[\chi_h](z)$. Then
\begin{equation}\label{eq:reciprocal}
\begin{aligned}
 \overline{\cM}_h\Delta\overline F(s)
 &=s\int e^{-z}\varphi_h(z)\Delta F(e^z/s)\,dz\\
 &=s\int \mathcal I[\chi_h](z)\Delta\cB(e^z/s)\,dz\\
 &=\int\widehat k_h(z)\avg{se^{-z}}\left(g(e^z/s)+v(e^z/s)\right)\,dz .
\end{aligned}
\end{equation}
The averaging measure on the left has mass one. The product rule gives
$\|\chi_h^{(a)}\|_\infty\lesssim_a h^{-1-a}$, so $\widehat k_h$ and its first
derivative satisfy the local bounds in \eqref{eq:kernel}, with tail $O(e^{-dz})$.
The signed integral is bounded independently of $h$. Indeed, \eqref{eq:testkernel}
and integration by parts give
$$
 \int\widehat k_h(z)\,dz
 =C_d\left(\int e^u\,d\nu_\alpha(u)\right)
 \prod_{j=1}^l(2j-1)\int e^z\chi_h(z)\,dz ,
$$
where the last integral is one and the exponential moment of $\nu_\alpha$
is finite. In fact the signed mass equals one, since the map in
\eqref{eq:abel} sends $F(t)=t$ to $\cB(t)=t$ and \eqref{eq:reciprocal}
then averages the constant function one.

For the $v$ terms use \eqref{eq:invert} and \eqref{eq:reciprocal}.
A logarithmic derivative of the input is a $z$ derivative in the first formula
and its negative in the second. Transfer it to the kernel by integration by parts.
The boundary terms vanish since the functions on the sphere are bounded and
the kernels decay exponentially. In the first variable the weight in
\eqref{eq:weak} costs at most $C t^{-\lambda}e^{(1+d\lambda)z}$ for $t\le2T$.
In the second, $u=se^{-z}\le2e^{1/4}/T<1$ and the measure $u^{d-1}\,du$
costs $s^{-d\lambda}e^{d\lambda z}$. For $a=0,1$, the bounds
$$
 \|e^{(1+d\lambda)z}k_h^{(a)}\|_{p'}
 +\|e^{d\lambda z}\widehat k_h^{(a)}\|_{p'}
 \lesssim h^{-\beta-a}
$$
follow by integrating on $[-h,1]$ and estimating the tails by $Ce^{-d(1-\lambda)z}$.
When $p=1$ we take the supremum on the entire tail and pair it with the
$L^1$ norm of the weighted data. This proves all the terms with $D_0$.

For the smooth terms set $G(t)=\avg t g(t)$ and
$\overline G(s)=\avg s g(1/s)$. On $[-h,1]$ the $L^p(dz)$
norms of $\partial_z G(te^z)$ and
$\partial_z\overline G(se^{-z})$ are bounded by
$C D_1 t^{1-\lambda}$ and $C D_1 s^{1-d\lambda}$, respectively,
using the derivative bounds with \eqref{eq:equator} and \eqref{eq:g}.
For instance, differentiating the factor $\avg{se^{-z}}$ costs
$O(s^2)$ here, with $s^2 A(s)\lesssim s^{1-d\lambda}$.
Pairing with the kernels costs $O(h^{-\beta})$ for
\eqref{eq:low1} and \eqref{eq:high1}. For the undifferentiated
estimates subtract the value at $z=0$, using that both kernels have
bounded integrals by the convolution formula in
Lemma~\ref{lem:inversion}. The remainder is controlled by the
derivative norm times $|z|^{1-\lambda}$, and
$$
       \int_{-h}^1 |z|^{1-\lambda}(h+|z|)^{-1-\alpha}\,dz
                      \lesssim L(h).
$$

For the tails, on each $[j,j+1]$, $j\ge1$, write $t'=te^j$,
$s'=se^{-j}$. For the function $G(te^z)$ and its $z$ derivative
the $L^p$ bounds are $C D_1(t')^{1-\lambda}$ if $t'\le1$ and
$C D_1(t')^d$ otherwise. The latter uses $G(t)=t\overline G(1/t)$
and
$$
       t'\left(A(1/t')+(t')^{d\lambda-1}\right)\lesssim (t')^d .
$$
For $\overline G(se^{-z})$ the respective bounds are
$C D_1 A(s')$ and $C D_1(s')^{1-d\lambda}$.
Multiplying by $e^{-(d+1)j}$ in the first case and by $e^{-dj}$
in the second gives summable tails. In the first case the part with
$te^j>1$ is bounded by $CD_1t^d\sum_{j\ge1}e^{-j}\lesssim D_1 t^{1-\lambda}$.
In the second case the derivative terms sum with ratio $e^{-d-1+d\lambda}$
and the undifferentiated terms use
$A(se^{-j})\le(1+j)e^{\max(0,d\lambda-1)j}A(s)$.
These bounds also control the subtracted constants, proving
\eqref{eq:low0}--\eqref{eq:high1}.

\subsection{Proof of the comparison with a ball}
\begin{proof}[Proof of Lemma~\ref{lem:near}]
We may suppose $\sigma<1/T$ by the radius bounds. For fixed $\sigma$
we keep $b_0$ and $L$ fixed and approximate $K$ as in Section~\ref{sec:coax}.
The additional brightness error tends to zero, so the bound with $D_0$
continues to hold with a fixed larger constant. We can therefore assume
that $K$ is smooth with positive curvature.
For $0<t\le T$ let $w=|a_K(t)-a_L(t)|>0$.
As in \eqref{eq:w}, on an interval of length $cw$ at parameters
comparable to $t+w$ the difference $\Delta F'$ has fixed sign
and magnitude at least $c_1 w(t+w)^{d-1}$.
Choose an average supported there with $h\sim w/(t+w)$.
Using \eqref{eq:low1} at its endpoint, and dividing by a factor
comparable to $t+w$, gives
$$
            w^{1+\beta}(t+w)^{d-1-\alpha}
                        \lesssim D_0/w+D_1 .
$$
If $w\ge\sigma$, the left side is at least $w^{1+m}$ and the
right side is $O(\sigma^{1+m})$. Hence
\begin{equation}\label{eq:smallgrad}
       |a_K(t)-a_L(t)|\lesssim\sigma\quad(0<t\le T).
\end{equation}

For $0<s\le1/T$ we use the convex function
$$
         \overline F_K(s)=\int_0^{A_K} x^{d-1}\max(1,sP_K(x))\,dx
$$
whose derivative is nonnegative and uniformly bounded.
For the comparison ball
$$
 \overline F_L'(s)=\int_{A_L/\avg s}^{A_L}
                           \frac{x^d\,dx}{\sqrt{A_L^2-x^2}}
$$
vanishes at zero and has derivative $A_L^d/\avg s^{d+2}$, hence is
uniformly Lipschitz on $[0,2/T]$.
For $w=|\Delta\overline F'(s)|>0$ we therefore have an interval
of length $cw$ at parameters comparable to $s+w$, contained in
$(0,2/T]$, on which this difference has fixed sign and magnitude
at least $w/2$. Choose the right interval for a positive difference
and the left for a negative difference, as for \eqref{eq:w}.
The average is now taken from the lower endpoint, with $h\sim w/(s+w)$.
By \eqref{eq:high1},
$$
       w^{1+\beta}(s+w)^{d\lambda-\beta}\lesssim D_0/w+D_1 .
$$
The left side is bounded below by a constant times $w^{1+m}$ since
$m\ge\max(\beta,d\lambda)$ and $s+w$ is bounded. We obtain
\begin{equation}\label{eq:largegrad}
      |\Delta\overline F'(s)|\lesssim\sigma,\quad 0<s\le1/T .
\end{equation}
In fact this holds up to $s=3/(2T)$ by decreasing $c$ so that
$c\|\Delta\overline F'\|_\infty\le1/(2T)$. This contains every averaging
interval for $s\le1/T$, since $e^{1/4}<3/2$.

Fix a small $\epsilon>0$ with $(1+\epsilon)\beta<m$.
For $\sigma\le s\le1/T$ use $h=(\sigma/s)^{1+\epsilon}/4$ in
\eqref{eq:high0}. The error of restoring the point value is
$O(\sigma s h)=O(\sigma^2)$ by \eqref{eq:largegrad}.
The first term of \eqref{eq:high0} satisfies
$$
  D_0 s^{-d\lambda} h^{-\beta}
   \lesssim D_0\sigma^{-\max(d\lambda,(1+\epsilon)\beta)}
   \le \sigma^2 .
$$
Also $D_1 A(s)\lesssim\sigma^2$ since $m>1$ and $m\ge d\lambda$.
For $\beta>1$ we have
$$
 D_1 s^{1-d\lambda}h^{1-\beta}
 \lesssim D_1\sigma^{-\max(d\lambda-1,(1+\epsilon)(\beta-1))}
 \le\sigma^2 .
$$
For $\beta<1$ use $s^{1-d\lambda}\lesssim A(s)$, and for $\beta=1$
we have $d\lambda\le1$ and $m>1$, which absorbs the logarithm.
This gives $|\Delta\overline F(s)|\lesssim\sigma^2$ also below
$\sigma$ by \eqref{eq:largegrad}. We have thus bounded the large
parameter contribution in \eqref{eq:parts} by $C\sigma^2$.

For $\sigma\le t\le T$ take $h=(\sigma/t)^{1+\epsilon}/4$.
By \eqref{eq:smallgrad} we have $u(t)\sim t$ and
$|\Delta F'(v)|\lesssim\sigma t^{d-1}$ for $t/2\le v\le t$.
On dividing the estimate for $|\Delta F(t)|$ by $t^{d-1}$, the
error of restoring the point value costs at most
$C\sigma^2(\sigma/t)^\epsilon$. By \eqref{eq:low0} the remaining
terms after this division are bounded by constant multiples of
$$
 \sigma^2(\sigma/t)^{m-(1+\epsilon)\beta}
       \quad\text{and}\quad \sigma^2(\sigma/t)^{m-1} L(h) .
$$
The second term uses precisely
$D_1t^{1-\lambda}/t^{d-1}=\sigma^2(\sigma/t)^{m-1}$ from \eqref{eq:equator}.
For $\beta>1$ the exponent in the second term after substituting
$h$ is $m-1-(1+\epsilon)(\beta-1)>0$. For $\beta\le1$ at most
a logarithm accompanies the positive power $m-1$. Each expression
therefore sums to $O(\sigma^2)$ over dyadic intervals of $t$.
Equations \eqref{eq:shell} and \eqref{eq:parts} bound
$|\Delta H(t)|$ by $C\sigma^2$ on this range.
Below $\sigma$ integrate \eqref{eq:smallgrad}. This proves the lemma.
\end{proof}

\section{Linear images and logarithmic distances}\label{sec:linear}
\subsection{Normalizing the polar of the projection body}
For $A\in GL_n(\R)$ define $\mathcal L(A)=|\det A|A^{-\mathsf t}$.
Then
$$
     \Pi(AK)=\mathcal L(A)\Pi K,\quad
     \mathcal L^{-1}(S)=|\det S|^{1/(n-1)}S^{-\mathsf t}.
$$
Indeed $|K+[0,v]|-|K|=b_K(v)$ by integrating lengths of parallel chords.
Applying this identity to $AK$ gives $b_{AK}(v)=|\det A|b_K(A^{-1}v)$.
The inverse formula follows since $|\det\mathcal L(A)|=|\det A|^{n-1}$.
The map $\mathcal L$ is multiplicative and fixes orthogonal maps.

For $P=\Pi K$ write $P^\circ$ for its polar and define
$$
 S_P=\left(\frac1{|P^\circ|}\int_{P^\circ}xx^{\mathsf t}\,dx\right)^{1/2},
                    \quad T_P=\mathcal L^{-1}(S_P) .
$$
The square root is positive definite. Suppose $K=A K_0$ with
$K_0$ a body of revolution, and let $P_0=\Pi K_0$ and $V=\mathcal L(A)$.
Then
$$
 S_P^2=V^{-\mathsf t}S_{P_0}^2 V^{-1},\quad
 O=S_P V S_{P_0}^{-1}\ \text{is orthogonal}.
$$
Thus $T_P K=O T_{P_0}K_0$.
The matrix $S_{P_0}$ acts by a scalar on the axis of $K_0$ and by
another scalar on its perpendicular space, and so does $T_{P_0}$.
It follows that the normalized body $T_P K$ is a body of revolution,
even when $K$ is an arbitrary linear image of one.

For $K,L\in\cK(r,R)$, the projection bodies $P=\Pi K$, $Q=\Pi L$
and their polars have fixed inner and outer radius bounds. So do
the images of the unit ball by the above normalizing maps.
Polar integration gives
$$
 S_P^2=
 \left(\frac1n\int_{\sph}h_P(u)^{-n}\,du\right)^{-1}
 \frac1{n+2}\int_{\sph}uu^{\mathsf t}h_P(u)^{-n-2}\,du .
$$
By smoothness of the matrix square root on fixed positive spectral
intervals this proves
$$
 \|S_P-S_Q\|+\|T_P-T_Q\|\lesssim \|h_P-h_Q\|_1\lesssim\eta_p(K,L).
$$
Consequently
$$
             \|h_{S_P P}-h_{S_Q Q}\|_p\lesssim\eta_p(K,L).
$$
Indeed first use $S_P$ on both bodies, noting that the induced
direction map $u\mapsto S_Pu/|S_Pu|$ has uniformly bounded
Jacobian and inverse Jacobian. In fact the Jacobian is
$|\det S_P|/|S_Pu|^n$ by polar integration. Then use the uniform Lipschitz bound
for $h_Q$ to change $S_P$ to $S_Q$ in the second term.
Section~\ref{sec:axes} now applies to $T_P K,T_Q L$.
Apply $T_P^{-1}$ to both and use the estimate for $T_P-T_Q$ to
return to $K,L$. The additional error $O(\eta_p)$ is absorbed
by the modulus in \eqref{eq:mod}. This proves its upper bound.

\subsection{Removing the radius bounds}
The class $\cR$ is invariant under arbitrary invertible linear maps.
For the first bound of Theorem~\ref{th:log} apply a common linear
map so that $B^n\subset K\subset\sqrt n B^n$ by John's theorem
\cite[Lecture~3]{Ball}. The maximal ellipsoid is centered at the origin
by symmetry and uniqueness.
The logarithmic distances of the original pair and of the
projected pair are unchanged under this common transformation.
If $D(\Pi K,\Pi L)\le1$, both projection bodies are between
fixed balls. Let $E$ be the John ellipsoid of $L$.
The inclusions
$\Pi E\subset\Pi L\subset n^{d/2}\Pi E$
give uniform upper and lower bounds for all semiaxes of $\Pi E$.
Each semiaxis is a dimensional constant times the product of
all but one of the semiaxes of $E$. Multiplying these products and
dividing gives upper and lower bounds for each semiaxis of $E$,
hence radius bounds for $L$. On these bounded classes logarithmic
and Hausdorff distances are comparable. Apply \eqref{eq:mod} at
$p=\infty$ for sufficiently small data, using the bounded radii for the
remaining compact range of errors. If $\td(\Pi K,\Pi L)<1$, lift nearly minimizing
linear maps by $\mathcal L^{-1}$ and use the first estimate.
For larger distances the bound on $\td(K,L)$ from John's theorem
suffices.

\section{Sharpness}\label{sec:examples}
\subsection{Truncation of two tips}
Take $r<S<U<R$. Let $K$ be the convex hull of $SB^n$ and
$\pm Ue_n$, and let
$$
                   L_\delta=K\cap\{|z|\le U-\delta\}.
$$
Both are bodies of revolution with the same axis. For small $\delta>0$
their Hausdorff distance is $\delta$. Vertical projection of each removed tip
onto the new facet moves every point by at most $\delta$, with equality at the apex.
The meridian has straight sides near each apex, so the facet radius is
$c_1\delta$ and the changed boundary has area $O(\delta^d)$. Cauchy's formula
therefore bounds every brightness error by $C\delta^d$.
This gives the obstruction $1/d$.
In fact $\td(K,L_\delta)\gtrsim\delta$. Otherwise there are
$\delta_i\downarrow0$ and invertible maps $A_i$ with
$\dist(A_iK,L_{\delta_i})=o(\delta_i)$. Both $A_i$ and their inverses
are bounded. A subsequential limit is an automorphism of $K$,
so by composing on the right we may assume $A_i\to I$.
Since $U>S$, in a fixed neighborhood of $e_n$ the support of $A_iK$ is then
given by the same vertex. Its second difference at $e_n$ with step
$c e_1$ vanishes for small fixed $c>0$.
Writing $h_i=h_{L_{\delta_i}}$, the new top facet gives
$$
 h_i(e_n+ce_1)+h_i(e_n-ce_1)-2h_i(e_n)\ge2cc_1\delta_i .
$$
By homogeneity the support errors at these three fixed vectors are
$o(\delta_i)$, a contradiction. The projected logarithmic
distances are $O(\delta^d)$ by the radius bounds, completing
Theorem~\ref{th:log}.

\subsection{A narrow equatorial band}
We give a second obstruction, $1/(1+d/p)$.
Take $r<A_0<S<R$ and start with $SB^n\cap\{|y|\le A_0\}$.
Fix an integer $M>d+3$.
Choose a smooth function $\Psi$ on the real line, zero for $v\le1$
and equal to $v$ for $v\ge2$, with
\begin{equation}\label{eq:mom}
               \int_1^\infty\Psi(v)v^{-3-2j}\,dv=0,\quad 0\le j<M .
\end{equation}
Start with $v$ times a smooth cutoff that rises from zero to one on
a compact subinterval of $(1,2)$ and add compactly supported corrections there.
The required linear system is invertible if we take as correction
functions the powers $v^{-3-2j}$ times a fixed nonnegative smooth
bump positive on an open interval. The coefficient matrix is their
weighted Gram matrix before multiplication by the bump.
Write $\Psi''=P_1-P_2$ with nonnegative smooth $P_i$ supported
in $(1,2)$, using a smooth majorant.

For large $T$ and small fixed $\kappa>0$ attach an annular strip
to the upper graph of each of two bodies, with radius and height
parametrized by $1\le v\le2$ by the equations
\begin{align*}
 \frac{x_i(v)^d}d&=\frac{A_0^d}d+\frac{\kappa}T\int_1^v P_i(w)\,dw,
                 & A_i&=x_i(2),\\
 z_i(v)&=Z_{i,*}+\int_v^2 T w\,x_i'(w)\,dw,
                 & A_i^{d-1}Z_{i,*}&=A_0^{d-1}\sqrt{S^2-A_0^2}.
\end{align*}
When the radius is constant so is the height. For $v_1<v_2$ with
$x_i(v_1)<x_i(v_2)$ the magnitude of the negative secant slope is
the average of $Tv$ with respect to $dx_i(v)$ on $[v_1,v_2]$.
It lies between $Tv_1$ and $Tv_2$, which gives concavity even across
intervals of constant radius.
For $0\le x\le A_0$ use the upper graph of $SB^n$ translated
vertically by $z_i(1)-\sqrt{S^2-A_0^2}$. The slopes at the junction
give a concave graph for large $T$. Complete the bodies by a
vertical side and reflection in the equator.
We have
$$
 A_i-A_0\lesssim\kappa/T,\quad
 |Z_{i,*}-\sqrt{S^2-A_0^2}|\lesssim\kappa/T,\quad
 |z_i(1)-Z_{i,*}|\lesssim\kappa .
$$
Thus both bodies belong to $\cK(r,R)$ for sufficiently small
fixed $\kappa$. Their equatorial radii satisfy
$A_1^d-A_2^d=d\kappa/T$, so their Hausdorff distance is at least
$c/T$.

The inner graphs have identical slopes and the side contributions
in \eqref{eq:F} coincide. The substitution
$x_i(v)^{d-1}\,dx_i(v)=(\kappa/T)P_i(v)\,dv$ yields
$$
 \Delta F(t)=\frac{\kappa}T\int_1^2\max(t,Tv)\Psi''(v)\,dv
             =\kappa\Psi(t/T).
$$
The second equality follows by integration by parts, using
$\int\Psi''=1$ and $\int v\Psi''(v)\,dv=0$.
For $t\ge T/2$, \eqref{eq:abel} gives
$|\Delta\cB(t)|\lesssim t/T$. For $0<t<T/2$ set $z=t/T$.
Using $X=z/v$ in \eqref{eq:abel} gives
$$
 \Delta\cB(t)=c_d\kappa z^2\int_1^\infty
       \Psi(v)v^{-3}(1-z^2/v^2)^{\alpha-1}\,dv=O(z^{2+2M}).
$$
Indeed the first $M$ terms of the Taylor expansion in $z^2/v^2$
vanish by \eqref{eq:mom}, and the remainder bound is uniform on
$[0,1/4]$. For $p<\infty$ split the integral in \eqref{eq:data}
at $1$ and $T/2$. The first part of the $p$th power is $O(T^{-(2+2M)p})$. On the
middle interval it is bounded by
$$
 C T^{-(2+2M)p}\int_1^{T/2} t^{(1+2M)p-d-1}\,dt
                  \lesssim T^{-p-d} .
$$
The last interval contributes $O(T^{-p-d})$. For $p=\infty$
the pointwise estimates suffice. Thus $\eta_p\le C T^{-1-d/p}$.
Taking $T=(C/s)^{1/(1+d/p)}$ gives the required lower bound.

\subsection{The logarithmic lower bound}
Assume $d=p=2$. Take $r<S<R$ and write $H_0(t)=S\avg t$.
We keep this support profile for $t\ge t_*$ with $t_*>0$ fixed
and small, prescribing the contact radii on the remaining interval.
Let $g(v)=1+v/4$ on $[0,1]$ and take
$\psi\in C_c^\infty((0,1))$ with
$$
                  \int\psi=0,\quad\int\psi' g^{-1/2}\ne0 .
$$
This is possible since $(g^{-1/2})'$ is nonconstant.
Set $g_1=g+\kappa\psi'$ and $g_2=g$.
For sufficiently small fixed $\kappa>0$ both functions are strictly
increasing from $1$ to $5/4$, and
$$
       c_*=\int_0^1(\sqrt{2g_1(v)}-\sqrt{2g_2(v)})\,dv\ne0
$$
by differentiation at $\kappa=0$.

Choose $a_*>0$ with $2a_*<H_0'(t_*)$ and $0<c<t_*/8$.
For a large integer $N$ set
$$
 \rho_j=a_*2^{j-N},\quad \tau=c a_*2^{-N},\quad
 w_j=\tau/\rho_j=c2^{-j},\quad 1\le j\le N .
$$
Inside $[t_*/2,3t_*/4]$ choose disjoint intervals
$[t_j,t_j+w_j]$ in order of increasing $j$. On their interiors set
$$
 a_i(t)=\rho_j\sqrt{2g_i((t-t_j)/w_j)}\quad (i=1,2).
$$
Each interval ends below the starting value of the next one, and
the last value is less than $H_0'(t_*)$.
Extend both radii monotonically with the same values in the gaps,
starting at zero and taking right limits at discontinuities.
For $0\le t\le t_*$ define
$$
                 H_i(t)=H_0(t_*)-\int_t^{t_*}a_i(v)\,dv .
$$
These are support profiles. Indeed, on the positive half-line
the extended functions are continuous, convex and nondecreasing,
and every supporting line from an interior point has nonnegative
slope and intercept. On the small interval the latter is at least
$H_0(t_*)-2t_*H_0'(t_*)>0$. Thus we can take the closed convex hull
of the rotations and equatorial reflections of the points
$(a_i(t)e_1,H_i(t)-t a_i(t))$. The supremum of the corresponding
linear functions recovers $H_i$. Since
$|H_i(t)-H_0(t)|\le 2t_*H_0'(t_*)$ on the small interval, the
radius bounds hold by the choice of $t_*$.

Integrating over the intervals gives
$$
                       |\Delta H(0)|=|c_*| N\tau .
$$
The $F_i$ profiles coincide on $t\ge t_*$. They have the same derivative there,
and the common support $S\avg t$ gives $A_i=S$, $Z_i(S)=0$ by the limit of
$H_i(t)-St$ as $t\to\infty$. Thus $F_i(t)-S^2t/2\to0$ for both bodies. By \eqref{eq:radius},
$$
    \Delta F(t)=\kappa\sum_{j=1}^N \rho_j^2 w_j\,
                               \psi((t-t_j)/w_j).
$$

By \eqref{eq:abel}, the contribution $B_j$ to $\Delta\cB$ of the
$j$th term vanishes for $t\ge t_j+w_j$. With $X=t/v$ the kernel is
$$
              c_2 t^2 v^{-3}(1-t^2/v^2)^{-1/2},\quad v>t.
$$
For $t_*/2\le v\le 3t_*/4$, the kernel and its first $v$ derivative
are bounded by $C(v-t)^{-1/2}$ and $C(v-t)^{-3/2}$ respectively.
For $t\ge t_j-w_j$ integrate directly. For $t<t_j-w_j$ subtract
the value of the kernel at $t_j$ using $\int\psi=0$. This gives
$$
 |B_j(t)|\lesssim
      \tau^2 w_j^{-1/2}(1+|t-t_j|/w_j)^{-3/2},
$$
since $\rho_j^2 w_j^{3/2}=\tau^2 w_j^{-1/2}$.
Using $L^1$ for the narrower term and $L^\infty$ for the other
gives
$$
 \int |B_i B_j|\,dt\lesssim\tau^4 2^{-|i-j|/2}.
$$
Consequently $\eta_2\lesssim\sqrt N\,\tau^2$ by \eqref{eq:data}.
For $s_N=C\sqrt N\,\tau^2$ the examples therefore give a lower
bound $c_1 s_N^{1/2}(\log(1/s_N))^{3/4}$ in \eqref{eq:mod}.
The ratio $s_{N+1}/s_N$ is bounded below by a positive constant,
so monotonicity gives the bound for all sufficiently small $s$.
This completes Theorem~\ref{th:mod}.

\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}